\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,graphicx,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={How short sequences control long ones},
pdfsubject={Ordered matrix products, recurrent learning and experiment design}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries How short sequences control long ones\par}
\vspace{.43em}
{\large A sharp inequality for ordered products and a rule for training lengths\par}
\vspace{.5em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
For any ordered list of contractions in dimension $D$, its product applied to a vector is a linear combination of the order-preserving subproducts of lengths $j<D$. Each coefficient is bounded by $\binom{n-j-1}{D-j-1}$, simultaneously sharp in the limit. This gives an exact worst-case rule for allocating training lengths in linear recurrent prediction. The same coefficients control escape from a low-dimensional subspace even in infinite-dimensional state spaces. A retained prefix suppresses transient components under invariance, while continuing leakage can defeat any prefix. For noisy terminal labels at lengths up to $H$, we exhibit real rotations that force a squared-risk cost proportional to $(n/H)^{4d-12}\log n$ before division by the sample budget and saturation, at every fixed width $d\ge4$ on a fair binary source. In a paired experiment with 64-state synthetic teachers, shifting measurements to later lengths reduced mean test RMSE from $.323$ to $.101$. Uniform weighting on the same late lengths reached $.100$.
\end{abstract}

\section{Can varying the transition make extrapolation worse?}

A learner sees outputs on short sequences. Its target is the result after a long sequence of operations, or after a large set of proposed changes. Every operation is individually nonexpansive. How far can two predictors disagree on a long computation if they agree to high precision on short ones? The difficulty is that a small output difference need not imply a small hidden-state difference.

Let $D$ denote the dimension of the space carrying a product, and put $b=D-1$. For $T=\{i_1<\cdots<i_j\}\subseteq[n]$, write
\[
 A_T=A_{i_j}\cdots A_{i_1},\qquad A_{\varnothing}=I.
\]
We call $T$ a subword. Its positions need not be consecutive. We work over $\R$ or $\C$ with the Hilbert norm. The matrices can vary arbitrarily across positions and need not be invertible.

\begin{theorem}[Ordered subproducts]\label{th:main}
Suppose $n>b$ and $\nm{A_i}_{\op}\le 1$ for every $i$. For every $v$ there exist scalars $c_T$, the same for all linear readouts, such that
\begin{equation}
 A_{[n]}v=\sum_{\substack{T\subseteq[n]\\ |T|\le b}} c_T A_T v,\qquad
 |c_T|\le B_{|T|},\qquad B_j=\binom{n-j-1}{b-j}.
 \label{eq:main}
\end{equation}
At fixed $D,n$, for every $\eps>0$ there exist identical real diagonal contractions and a unit vector $v$ such that \emph{every} representation satisfying \eqref{eq:main} has $|c_T|\ge B_{|T|}-\eps$ for every $T$. For general operators the upper bound becomes $B_{|T|}\prod_{i\notin T}\nm{A_i}_{\op}$.
\end{theorem}

For $D=2$, every long output is controlled by the initial output with weight $n-1$ and each single-operation output with weight one. At $D=3,n=4$, the weights on the empty word, the four singletons and the six pairs are $3,2,1$, respectively. If all eleven outputs have magnitude at most $\eps$, the last output has magnitude at most $17\eps$.

The coefficients depend on the transitions and starting vector. We obtain a comparison between models, without giving a linear extrapolator with known coefficients independent of the model.

\smallhead{What is classical.}
For one repeated transition the short products collapse to powers. In that case, the sums of the bounds within a layer,
\begin{equation}
 W_j=\binom nj B_j
     =\binom nb\binom bj\frac{n-b}{n-j},
 \quad 0\le j\le b,
 \label{eq:weights}
\end{equation}
are classical. Makai's sharp discrete power-sum constant is treated by de Bruijn~\cite{bruijn}. Belton, Guillot, Khare and Putinar~\cite{bgkp} give the exact weighted quadratic constants for repeated diagonal operators. Apply their positivity result to a rank-one matrix $zz^*$ and test on $w$. For positive $p_j$ and $|z_i|\le1$, their theorem gives
\[
 |\langle w,z^{\circ n}\rangle|^2
 \le\left(\sum_{j=0}^b W_j^2/p_j\right)
       \sum_{j=0}^b p_j|\langle w,z^{\circ j}\rangle|^2
\]
where powers are entrywise. The hook Schur calculation of Ostrovskii and Shcherbakov~\cite{os} also gives \eqref{eq:weights}. The repeated-operator constants and coalescing-node extremizers have direct precedents.

Our question is whether a computation with a \emph{different operation at every position} has this same envelope. There is no common scalar spectrum in general. Polarizing a polynomial in one matrix combines several orders. Multivariate Cayley--Hamilton identities such as~\cite{ayy} have separate commutation or symmetrization hypotheses. In \eqref{eq:main} each ordered subword has a simultaneous individual bound. A common list of coefficients valid for the whole space would be a stronger claim.

\smallhead{Applications.}
We compare two recurrent machines of widths $d_1,d_2$ in dimension $D=d_1+d_2$. Section~\ref{sec:learn} obtains the exact worst-case amplification of training error. At the shortest sufficient horizon, the optimal probability of length $j$ is proportional to $W_j$. For large targets it approaches a binomial law. Section~\ref{sec:fisher} gives a local statement for an entire parameter space. Sections~\ref{sec:long} and~\ref{sec:finite} cover larger training horizons and noisy samples. Section~\ref{sec:effective} replaces ambient dimension by a measured subspace residual. Section~\ref{sec:joint} separates a pilot bound from an obstruction due to hidden rotations. Section~\ref{sec:tests} tests these results on scalar and input-dependent recurrences.

\section{Proof of Theorem~\ref{th:main}}
The proof has two parts. We group continuations of a partial computation before taking their norms. Within each group, determinants bound the cost of undoing the orthogonal projections. A partition by the last omitted operation then gives the exact count.

\subsection{A tree of orthogonal residuals}
Assume $v\ne0$ and normalize it to unit length. Use $\max\varnothing=0$. We build a tree whose nodes are increasing lists $S=(i_1,\ldots,i_s)$. A child $Sj$ appends $j>\max S$. Write $S^-$ for the parent. Each path carries orthonormal vectors $u_0=v,\ldots,u_s$ and a vector
\[
 q_S=(\beta_1\cdots\beta_s)u_s,\qquad q_{\varnothing}=v .
\]
Let $P_S$ be the projection onto the orthogonal complement of these $s+1$ vectors. Adopt $P_{\varnothing^-}=I$. Set
\[
 q_{Sj}=P_S A_j q_S,\qquad
 \beta_{s+1}=\nm{P_S A_j u_s},\qquad
 u_{s+1}=P_S A_j u_s/\beta_{s+1}.
\]
If $\beta_{s+1}=0$ omit this child and its descendants. There are at most $b$ departures along any path. Vectors in different branches need not be orthogonal (Figure~\ref{fig:tree}).

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,
    branch/.style={draw=navy!55,->,line width=.65pt},
    state/.style={rounded corners=2pt,draw=navy!55,fill=navy!4,
        minimum width=1.22cm,minimum height=.57cm},
    focus/.style={state,draw=pine,fill=pine!7,text=pine}]
\node[focus] (a) at (.8,1.55) {$q_\varnothing$};
\node[focus] (b) at (3.25,2.80) {$q_1$};
\node[state] (c) at (3.25,1.55) {$q_2$};
\node[state] (d) at (3.25,.30) {$q_3$};
\node[state] (e) at (5.65,3.28) {$q_{12}$};
\node[focus] (f) at (5.65,2.27) {$q_{13}$};
\node[state] (g) at (5.65,1.03) {$q_{23}$};
\draw[branch,pine] (a) -- (b);
\draw[branch,pine] (b) -- (f);
\draw[branch] (a) -- (c);
\draw[branch] (a) -- (d);
\draw[branch] (b) -- (e);
\draw[branch] (c) -- (g);
\draw[graytext!40] (6.95,.05)--(6.95,3.55);
\node[anchor=west,text=pine,font=\small\bfseries] at (7.35,3.15) {One path through positions 1 and 3};
\node[anchor=west] at (7.35,2.38) {$q_1=P_\varnothing A_1v$};
\node[anchor=west] at (7.35,1.61) {$q_{13}=P_1 A_3 q_1$};
\node[anchor=west] at (7.35,.84) {$\nm{q_{13}}=\beta_1\beta_2$};
\node[anchor=west,text=graytext,font=\footnotesize] at (7.35,.18) {$P_1$ removes the span of $v$ and $q_1$.};
\end{tikzpicture}
\caption{Possible residuals through depth two for three positions. The highlighted path builds one orthogonal frame. The vectors on separate branches need not be orthogonal. A zero residual removes its whole branch.}
\label{fig:tree}
\end{figure}

Each node has a continuing vector $z_S(t)$ for $t\ge\max S$. Write $a_S(t)q_S$ for its projection onto the line through $u_s$. Start at $z_\varnothing(0)=v$. At time $t$ an older node continues and, when the residual is nonzero, creates a new child according to
\begin{equation}
 z_S(t)=P_{S^-} A_t z_S(t-1),\qquad
 z_{St}(t)=a_S(t-1)q_{St}.
 \label{eq:rule}
\end{equation}
Thus $z_\varnothing(t)=A_{[t]}v$. By induction $z_S(t)$ is in the range of $P_{S^-}$, with $\nm{z_S(t)}\le\nm{q_S}$ and $|a_S(t)|\le1$. In particular the total influence of long stretches of computation will enter through vectors with this norm bound.

\begin{lemma}[Two truncations]\label{lem:tree}
For $0\le a\le b$ define $G_a(t)=\sum_{S\subseteq[t],|S|\le a}a_S(t)q_S$ over present nodes, and put $G_{-1}(t)=0$. Then $G_b(t)=A_{[t]}v$, and
\begin{equation}
 G_a(t)=A_t G_{a-1}(t-1)+
 \sum_{\substack{S\subseteq[t-1]\\|S|=a}}
         (I-P_S) A_t z_S(t-1) \qquad(t\ge1).
 \label{eq:trunc}
\end{equation}
\end{lemma}
\begin{proof}
We have the identity
\[
 z_S(t)=a_S(t)q_S+\sum_{j=\max S+1}^{t} z_{Sj}(t).
\]
At birth the sum is empty. In advancing a step, project the continuing vector by $P_S$. The previous line component produces the new child and the previous children continue under $P_S A_t$. This proves the identity, using $P_SP_{S^-}=P_S$. Iterating it to depth $a$ gives both
\[
 A_{[t]}v-G_{a-1}(t)=\sum_{|S|=a}z_S(t),\qquad
 A_{[t]}v-G_a(t)=\sum_{|S|=a}P_Sz_S(t),
\]
where absent or unborn lists contribute zero. At depth $b$ the projections vanish. Apply $A_t$ to the first formula at $t-1$ and subtract the second at $t$. A node born at $t$ has zero projected residual. For earlier nodes use \eqref{eq:rule}. The difference is \eqref{eq:trunc}.
\end{proof}

The first summand in \eqref{eq:trunc} retains an ordinary, uncompressed operation. The other summands remove that operation from the word, moving its influence to the coefficients. Directly stopping a projected trajectory and treating its remaining operations as uncompressed would lose this identity.

\subsection{A determinant for each subword}
For a node $S=(i_1,\ldots,i_a)$ and $J\subseteq[a]$ write $S_J=\{i_j:j\in J\}$. All the following vectors use the frame of this one path.

\begin{lemma}[Projected output]\label{lem:minor}
If $\nm{y}\le\nm{q_S}$, then $(I-P_S)y$ is a combination of the $A_{S_J}v$, with every coefficient of modulus at most one.
\end{lemma}
\begin{proof}
Use the $(a+1)\times(a+1)$ matrix $H$ given by
\[
 H_{kj}=u_{k-1}^* A_{i_j}u_{j-1}\quad (j\le a),\qquad
 H_{k,a+1}=u_{k-1}^* y/\nm{q_S}.
\]
Each column has norm at most one. The definition of a child makes $H$ upper Hessenberg with subdiagonal $\beta_1,\ldots,\beta_a$. The formula we need is
\begin{equation}
 (I-P_S)y=\sum_{J\subseteq[a]}(-1)^{a-|J|}
        \det H_{[a+1]\setminus J,[a+1]\setminus J}\ A_{S_J}v.
 \label{eq:minor}
\end{equation}
This includes $a=0$. Hadamard's inequality then gives the claim.

To prove \eqref{eq:minor}, write $q_j$ for the vector at the length-$j$ prefix of this path. Projection gives
\begin{equation}
 q_j=A_{i_j}q_{j-1}-
       \sum_{l=1}^j H_{lj}(\beta_l\cdots\beta_{j-1})q_{l-1}.
 \label{eq:projection}
\end{equation}
We claim the expansion of $q_j$ assigns to $J\subseteq[j]$ the coefficient
$(-1)^{j-|J|}\det H_{[j]\setminus J,[j]\setminus J}$. Empty determinants and empty products are one. The base case is immediate. When $j\in J$ only the first term of \eqref{eq:projection} contributes. Otherwise expand the indicated minor along the last column. For any deleted index $k\in J$, the retained rows and columns strictly before and after $k$ form an upper block-triangular matrix. Thus only $l>\max J$ can contribute. The cofactor at $l$ is the earlier principal minor on $[l-1]\setminus J$ times the subdiagonal product $\beta_l\cdots\beta_{j-1}$, with sign $(-1)^{l+j}$ since all deletions precede $l$. Multiplying by $(-1)^{j-|J|}$ gives precisely the negative of the earlier coefficient's sign. This proves the claim by induction. For the last column the projection is the sum itself, with no leading minus sign. The same expansion gives \eqref{eq:minor}.
\end{proof}

\subsection{Counting by the last absent position}
Unroll \eqref{eq:trunc} starting at $(a,t)=(b,n)$. After taking the first summand $h$ times, the second summand contains all $h$ terminal positions $n-h+1,\ldots,n$. It omits $n-h$ and uses a list $S$ of $b-h$ positions from $[n-h-1]$. Apply Lemma~\ref{lem:minor} to $y=A_{n-h}z_S(n-h-1)$. Its norm meets the hypothesis. Each subword of $S$ occurs once with coefficient at most one in modulus.

Every final word $T$ of size at most $b$ specifies a unique such $h$, its run of terminal positions. Its other $|T|-h$ positions must be in $S$. Hence the total number of possible contributions to $T$ is at most
\[
 \binom{n-h-1-(|T|-h)}{b-h-(|T|-h)}=B_{|T|}.
\]
This proves the identity for contractions. If no factor is zero, divide each by its operator norm and multiply through by the product of the norms. If any factor is zero, the zero expansion works.

\subsection{All layers are necessary}
Let $A_i=A=\mathrm{diag}(\lambda_1,\ldots,\lambda_D)$ with distinct $\lambda_i\in(0,1)$ tending to one. Choose a real unit $v$ with all entries nonzero. The sum of the coefficients $c_T$ over $|T|=j$ must be the coefficient of $x^j$ in the unique degree-at-most-$b$ interpolant to $x^n$ on these nodes. To see convergence, take the remainder of $x^n$ modulo the monic polynomial $\prod_i(x-\lambda_i)$. Its coefficients vary continuously, and at the limit we obtain the Taylor polynomial at one. The coefficient of $x^j$ is then
\[
 \sum_{l=j}^b (-1)^{l-j}\binom nl\binom lj
   =(-1)^{b-j}\binom nj\binom{n-j-1}{b-j}=(-1)^{b-j}W_j.
\]
It saturates the layer sum of all individual caps. If even one magnitude in a layer were below its cap by a fixed amount, the sum could not approach this value. There are finitely many layers. This proves simultaneous sharpness and completes Theorem~\ref{th:main}. \hfill$\square$

\section{An exact training distribution for short sequences}\label{sec:learn}
A width-$d$ model has final output
\begin{equation}
 f(x_1,\ldots,x_n)=L A(x_n)\cdots A(x_1)v,\qquad \nm{A(x)}_{\op}\le1 .
 \label{eq:model}
\end{equation}
The map from a symbol or feature vector to an operator may be nonlinear. It must depend on that input alone, with no additional history. Position labels may be part of the input if retained when symbols are removed. The readout $L$ is linear, possibly vector-valued, and $\varnothing$ gives $Lv$. We assume all maps measurable. For two models with a common output space write $e(x)=\nm{f(x)-g(x)}$. Their difference has the representation \eqref{eq:model} in dimension $D=d_1+d_2$ by taking a block diagonal transition, stacked starts and the difference readout.

Let $X$ have \emph{any} law on words of length $n>b=D-1$. To sample a short word, draw $j\in\{0,\ldots,b\}$ with probabilities $p_j$, then a uniform $j$-subset $T$ independently of $X$, and retain the subword $X_T$ in order. Define
\[
 \mathcal E_n^2=\E\,e(X)^2,\qquad
 \mathcal E_p^2=\sum_{j=0}^b p_j\binom nj^{-1}\sum_{|T|=j}\E\,e(X_T)^2 .
\]
For iid symbols this is exactly fresh training at the specified short lengths. For dependent sequences one needs the stated subword marginals. A fresh prefix may have a different law.

\begin{theorem}[Sharp error transfer]\label{th:transfer}
For $p_j>0$ the least constant valid simultaneously for all models of these widths is
\begin{equation}
 \mathcal E_n\le C(p)\mathcal E_p,\qquad
 C(p)=\left(\sum_{j=0}^b W_j^2/p_j\right)^{1/2}.
 \label{eq:transfer}
\end{equation}
This is sharp for every law of $X$, even with input-independent real diagonal transitions and start and readout norms at most one. Omitting any layer makes the universal constant infinite. The minimum over all laws on subwords of size at most $b$ is
\begin{equation}
 K_{n,b}=\sum_{j=0}^b W_j,\qquad
 p_j^*=\frac{W_j}{K_{n,b}} .
 \label{eq:design}
\end{equation}
Sampling uniformly within each layer with these masses attains the minimum. Every minimizer must have these layer masses.
\end{theorem}
\begin{proof}
The triangle inequality applied to \eqref{eq:main} gives $e(X)\le\sum_{j=0}^b W_j\binom nj^{-1}\sum_{|T|=j}e(X_T)$. Weighted Cauchy--Schwarz on individual terms followed by expectation yields \eqref{eq:transfer}.

For the lower bound use the same diagonal construction as in Section 2. Any desired real scalar sequence $h(0),\ldots,h(b)$ can be realized by $h(k)=\sum_i a_i\lambda_i^k$ via the nonsingular Vandermonde matrix. Split the nodes into two sets of sizes $d_1,d_2$, and negate the coefficients of the second set to realize $h$ as a difference. Scaling all amplitudes down by a common positive factor makes both start and readout norms at most one. For instance factor each amplitude into a signed and an unsigned square root of its magnitude.

Choose $h(j)=(-1)^{b-j}W_j/p_j$ before this scaling. The limit of the quotient is $C(p)$ by the interpolant calculation. If a length is absent, use a single nonzero value there, giving zero training discrepancy and nonzero target discrepancy. These examples only depend on length and apply to any within-layer sampling. Finally $(\sum W_j)^2\le\sum W_j^2/p_j$ with equality exactly for \eqref{eq:design}.
\end{proof}

\smallhead{Consequences.}
For $1<p<\infty$, the analogous $L^p$ constant with layer probabilities $\pi_j$ is $\big(\sum_j\pi_j (W_j/\pi_j)^{p/(p-1)}\big)^{(p-1)/p}$ by H\"older and the same extremizers. For uniform pointwise errors the sharp constant is $K_{n,b}$. These statements concern the ratio of errors. The extremizers can have tiny absolute signals after normalization. Section~\ref{sec:finite} treats absolute errors separately.

For fixed $b$ and $n\to\infty$, $p_j^*\to2^{-b}\binom bj$ and $K_{n,b}\sim2^b n^b/b!$. Uniform sampling from all eligible subsets instead gives $p_0=1/\sum_{j\le b}\binom nj$ and a ratio $C(p)/K_{n,b}=\Theta_b(n^{b/2})$, by \eqref{eq:weights} and the term $j=0$. At $d_1=d_2=2$ and $n=16$, the four optimal masses are $(455,1456,1560,560)/4031$ (Figure~\ref{fig:design}). The best possible multiplier is already 4031. Even optimal sampling may therefore require exceptionally precise short predictions.

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Each width & Target length & $K_{n,b}$ & Equal lengths / best & Equal subsets / best\\
\midrule
2&8 &351&1.116&1.689\\
2&16 &4,031&1.118&3.932\\
2&64 &325,375&1.118&27.373\\
3&64 &234,143,743&1.215&104.475\\
5&64 &13,042,632,392,703&1.362&587.526\\
\bottomrule
\end{tabular}
\end{center}
The last two columns compare root error multipliers, not observed errors in fitted networks.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\node[navy] at (5.7,3.63){Probability of each training length for a target of 16};
\foreach \y/\l in {2.85/Equal lengths,1.89/Equal subsets,0.93/Transfer}{
\node[anchor=east] at (2.15,\y){\l};}
\foreach \y/\a/\b/\c/\d in {2.85/0.25/0.25/0.25/0.25,1.89/0.00143/0.02296/0.17217/0.80344,0.93/0.11288/0.36120/0.38700/0.13892}{
\fill[clay] (2.3,\y-.29) rectangle ({2.3+9*\a},\y+.29);
\fill[pine] ({2.3+9*\a},\y-.29) rectangle ({2.3+9*(\a+\b)},\y+.29);
\fill[navy] ({2.3+9*(\a+\b)},\y-.29) rectangle ({2.3+9*(\a+\b+\c)},\y+.29);
\fill[graytext!27] ({2.3+9*(\a+\b+\c)},\y-.29) rectangle (11.3,\y+.29);
}
\foreach \x/\co/\tx in {2.32/clay/Zero,4.68/pine/One,6.94/navy/Two,9.36/graytext!27/Three}{
 \fill[\co] (\x,0) rectangle (\x+.24,.24);
 \node[anchor=west] at (\x+.31,.12){\tx};}
\end{tikzpicture}
\caption{Two width-two models can require information from lengths zero through three. Choosing uniformly among the 697 eligible subsets puts $80.3\%$ of observations at length three. The minimax transfer law puts $13.9\%$ there. Zero denotes the empty input, which measures the initial response.}
\label{fig:design}
\end{figure}

\smallhead{Rehearsing a few edits.}
At position $i$, take a default orthogonal or unitary step $U_i$ and a replacement contraction $V_i$. These can be learned, and may differ across the two predictors. Let $Q_i=U_i\cdots U_1$ with $Q_0=I$. In the moving frame $Q_i^*$ the default becomes identity and the replacement becomes $Q_i^*V_i Q_{i-1}$, a contraction. Absorb $Q_n$ into the readout. Theorem~\ref{th:transfer} now controls the error after \emph{all} proposed changes using the error after random sparse subsets of them. Use $V_i=I$ for omission if positions are retained or the other transitions do not depend on renumbering. This is an output stability result. It does not compute an edit without the original input.

The default assumption is essential. In width one let every default be zero and every replacement be one, with unit start and readout. Compare with a predictor identically zero. Every proper subset of changes agrees exactly, and the full set disagrees by one. Replacing zeros by $\eta>0$ makes the defaults invertible, yet the maximum discrepancy through $b<n$ changes is at most $\eta^{n-b}$. A uniform theorem cannot simply assume invertibility. Similarly a many-to-one final classification can erase all small differences before a threshold crossing. The norm in \eqref{eq:transfer} concerns the linear output.

\section{All directions of the parameter space}\label{sec:fisher}
Let $\theta\in\R^P$ vary in an open set, and suppose $f_\theta$ is a differentiable real-output-vector family of width $d$ satisfying \eqref{eq:model} for every $\theta$. Define $J_\theta(x)=\partial f_\theta(x)/\partial\theta$ and, for $b=2d-1$,
\[
 F_n(\theta)=\E[J_\theta(X)^\top J_\theta(X)],\qquad
 F_p(\theta)=\E[J_\theta(X_T)^\top J_\theta(X_T)] .
\]
Assume these expectations exist. In a Gaussian observation model of identity covariance these are Fisher information matrices for a random design independent of the parameters, with the input observed.

\begin{theorem}[Sharp information comparison]\label{th:info}
For every parameter dimension $P$ and every $\theta$,
\begin{equation}
 F_n(\theta)\preceq C(p)^2 F_p(\theta).
 \label{eq:info}
\end{equation}
The same $C(p)$ as in \eqref{eq:transfer} is necessary when the bound is to hold over all such families. In particular, any parameter direction invisible on the short distribution remains invisible on the target distribution.
\end{theorem}
\begin{proof}
Fix a word $x$ and direction $u$. Apply the squared pointwise comparison of Theorem~\ref{th:transfer} to $f_{\theta+\delta u}$ and $f_\theta$. Divide by $\delta^2$ and take the limit in the finite sum over subwords. Integrate the resulting inequality. No exchange of derivative and expectation is needed.

For sharpness use just $2d$ parameters with
\[
 f_\theta(x)=\sum_{i=1}^d a_i\lambda_i^{|x|},\quad
 0<\lambda_1<\cdots<\lambda_d<1,\quad a_i>0,\quad \sum_i a_i<1 .
\]
This is a width-$d$ model with diagonal transitions and two end vectors with coordinates $\sqrt{a_i}$. Its directional derivatives at length $k$ have the form
\[
 h(k)=\sum_i \big(u_i\lambda_i^k+v_i a_i k\lambda_i^{k-1}\big).
\]
Their first $2d$ values are free. Indeed a polynomial of degree at most $2d-1$ vanishing together with its derivative at all $d$ nodes must be zero. Thus the map from a polynomial's coefficients to these evaluations is invertible, as is its transpose. The forecast $h(n)$ from the first $2d$ values uses the coefficients of the remainder of $x^n$ modulo $\prod_i(x-\lambda_i)^2$. Letting all nodes approach one gives the same alternating weights as before. Choose a direction realizing $h(j)=(-1)^{b-j} W_j/p_j$ to obtain the lower bound.
\end{proof}

The kernel implication is a local one. Near a poorly conditioned point a large parameter perturbation may be needed for any appreciable response. The matrix inequality supplies neither a positive lower bound on information nor a claim about gradient descent. It compares exactly the directions that matter at the target, including when $F_p$ is singular. It allows any smooth parameter sharing within the model.

\section{When longer training sequences are available}\label{sec:long}
The shortest sufficient horizon need not be a sensible one for noisy prediction. We now let the training horizon grow with the intended use. Throughout this section symbols are iid from the same law, the models use the same transition rule at every length, and $e_j^2=\E e(X_{1:j})^2$ with $e_0=e(\varnothing)$. Let
\[
 U_H^2=(H+1)^{-1}\sum_{j=0}^H e_j^2 .
\]

\begin{theorem}[Changing the horizon]\label{th:horizon}
For $b=d_1+d_2-1\ge1$ and $n>H\ge b$, we have
\[
 e_n\le C_b (n/H)^b U_H .
\]
Here and below $C_b,c_b>0$ denote constants depending only on $b$. For every probability distribution on training lengths up to $H$, even one optimized for $n$, the corresponding best multiplier is at least $c_b(n/H)^b$.
\end{theorem}
\begin{proof}
For $b\le H<4b$ use \eqref{eq:transfer} with equal masses on $0,\ldots,b$. The root error there is at most $\sqrt{(H+1)/(b+1)}\,U_H$. Since $K_{n,b}\le 2^b\binom nb$, this proves the assertion in that range.

For $H\ge4b$ choose an integer $r$ uniformly in $0,\ldots,\lfloor H/3\rfloor$ independently of $X$. Always keep the first $r$ letters and make their output states the new starting vectors. Partition the remaining $n-r$ letters into
$m=\lceil4bn/H\rceil$ consecutive blocks with sizes differing by at most one, using any deterministic rule. Empty blocks act by identity. Every block acts by a contraction. Apply the pointwise short-subword theorem to the $m$ block products conditional on $r$ and the input. Keep at most $b$ blocks with the optimal distribution for $(m,b)$, independent of $r$ and $X$. If $J$ is one of these subsets of size $j$, the retained length $\ell_J(r)$ satisfies
\[
 |\ell_J(r)-[r+(n-r)j/m]|\le j,\qquad
 \ell_J(r)\le H/3+H/4+b\le H .
\]
For fixed $J$ the affine function in brackets has slope at least $3/4$. Each possible length has at most $1+8b/3$ preimages, with the integer count rounded down if necessary. Its probability is therefore at most $C_b/(H+1)$. Given $r,J$ the retained letters have exactly the iid law of that length. Averaging the squared comparison bounds $e_n^2$ by $C_b K_{m,b}^2 U_H^2$, which suffices since $m\le(4b+1)n/H$. The random prefix prevents any one short length from receiving excessive mass.

For the lower bound take $D=b+1$ diagonal nodes $\exp(-i/n)$ for integers $i=0,\ldots,b$. The binomial expansion realizes $h(j)=(1-\exp(-j/n))^b$ as a difference by splitting the signed coefficients across the two models. A constant rescaling if needed does not affect ratios. Every training value has magnitude at most $(H/n)^b$, while $h(n)=(1-e^{-1})^b$.
\end{proof}

\section{Noisy labels and a sample barrier}\label{sec:finite}
Fix a finite alphabet of size $q$ and a positive width $d$. Consider the real scalar models in \eqref{eq:model} with both end vectors of norm at most one. The target loss is mean squared error on a fresh length-$n$ iid word from a fixed distribution. Each training measurement gives the word and $f(X)+Z$, where $Z$ is fresh standard Gaussian noise. Let $\mathcal R_M(n,H)$ be the minimax target risk with $M\ge1$ examples of lengths at most $H$, permitting adaptive choice of training words and arbitrary estimators. The lower bound also applies if the learner cannot choose the words. We count observations, with no computational constraint.

\begin{theorem}[Noisy extrapolation]\label{th:stat}
Let $b=2d-1$, $p=qd^2+2d$ and $n>H\ge b$. Then
\begin{equation}
 c_d\min\left\{1,\frac{(n/H)^{2b}}M\right\}
 \le \mathcal R_M(n,H)\le
 C_d\min\left\{1,\frac{(n/H)^{2b}\,p\log(2+H)}M\right\}.
 \label{eq:samples}
\end{equation}
The upper bound uses only iid training words with uniformly random lengths from $0$ to $H$. If $H<b$ and $n\ge b$, the risk is bounded below by a positive constant depending only on $d$, even for noiseless observations and unlimited training.
\end{theorem}
\begin{proof}
For the lower bound put
\[
 \eta=\min\{1/n,M^{-1/(2b)}/H\},\qquad
 h(j)=2^{1-b}(1-e^{-\eta j})^b .
\]
Since $b$ is odd, the even and odd binomial terms give two width-$d$ models. Each is a positive mixture of powers with total mass one. Use diagonal nodes $e^{-i\eta}$ and square-root mass end vectors. Their difference is $h(j)$ on every word of length $j$. For any adaptive policy the relative entropy of the two transcript laws is at most
\[
 \tfrac M2\max_{j\le H}h(j)^2\le\tfrac12
\]
by the chain rule and the Gaussian shift formula. Total variation is at most $1/2$ by Pinsker. Selecting the closer target from a scalar prediction on a fresh test word gives a test with average error at least $1/4$. On an error, squared prediction loss is at least $h(n)^2/4$. Since $\eta n\le1$, $1-e^{-\eta n}\ge (1-e^{-1})\eta n$, proving the lower bound.

For $H<b$, use nodes $i/b$ for $0\le i\le b$ with the same two sets of weights. Up to sign the difference at length $j$ is $2^{1-b}$ times the probability of seeing all $b$ boxes in $j$ independent uniform throws. This is inclusion-exclusion, with zeroth powers equal to one. The difference is zero for $j<b$ and at least $2^{1-b}b!/b^b$ at $j\ge b$.

For the upper bound minimize empirical squared error on the compact parameter set. Continuity and compactness give a measurable minimizer. Each prediction on a short word is a polynomial of degree at most $H+2$ in the $p$ parameters, with range in $[-1,1]$. Lemma~\ref{le:poly} below bounds expected squared error on the training law by $Cp\log(2+H)/M$. Apply Theorem~\ref{th:horizon} conditional on the fit. The zero predictor gives the cap of one.
\end{proof}

\subsection{Estimation without a sample logarithm}

We use the normalized polynomial-image packing argument of Zhou and Zhu~\cite[Lemma C.2]{zz}, tracking the degree and scale for chaining. For related treatments of polynomial images and localization in squared loss see \cite{zk,lrs}.

\begin{lemma}[Polynomial regression]\label{le:poly}
Consider a measurable least-squares fit to $M$ iid inputs with responses $f(X_i)+Z_i$, where $Z_i$ are independent standard Gaussians independent of the inputs. The truth belongs to the fitted class. Suppose all predictions are in $[-1,1]$ and at each input are polynomials of degree at most $L\ge1$ in $p\ge1$ real parameters. For a compact parameter set and measurable predictors, expected squared error against $f$ on an independent draw is at most $Cp\log(2+L)/M$.
\end{lemma}
\begin{proof}
For any $M$ inputs write $a=(g(X_i)-f(X_i))_i$ and consider the unit vectors $u=a/\nm a$ for nonzero differences. Include their negatives. An $\eta$-packing of size $K\ge2$, $0<\eta\le1$, can be distinguished by $m=\lceil 3\pi\log(K)/\eta\rceil$ homogeneous hyperplanes. One random Gaussian normal separates any pair with probability equal to their angle divided by $\pi$, at least $\eta/\pi$. A union bound gives a realization with no zero signs and all codes distinct. For $m\ge p$, Warren's strict sign bound~\cite{warren} gives
\[
 K\le 2(4eLm/p)^p.
\]
Normalization does not affect signs. If $m<p$ then $\log K=O(p)$. Otherwise $z=\log(K)/p$ satisfies $z\le\log(CL/\eta)+\log z$, hence $\log K\le Cp\log(CL/\eta)$ by $\log z\le z/2$.

For a vector $V$ of independent standard Gaussians or independent uniform signs,
\[
 \E\sup_u |\langle V,u\rangle|^2\le Cp\log(2+L)=:W.
\]
Telescope approximations on maximal $2^{-j}$-packings, starting from zero. At level $j\ge1$ each increment has norm at most $3\cdot2^{-j}$ and their number is bounded by the product of consecutive packing sizes. Integrating the union of the subgaussian tails gives an $L^2$ norm at most $C2^{-j}\sqrt{p(\log(2+L)+j)}$ for the maximum. The initial packing obeys the same estimate at $j=0$. Sum these norms. Empty direction sets contribute zero.

Let $h=g-f$, let $\hat h$ be the fitted difference and let $P,P_M$ denote population and empirical averaging. The least-squares inequality $\nm{\hat a}^2\le2\langle Z,\hat a\rangle$ gives $\E P_M\hat h^2\le4W/M$. Replace $P$ by an independent empirical average inside an expected supremum and randomly swap each pair. Splitting the supremum between the two halves gives
\[
 \E\sup_h (P-2P_M)h^2
 \le \frac2M\E\sup_a\left(\frac32\sum_i \epsilon_i a_i^2-\frac12\nm a^2\right).
\]
Here $\epsilon_i$ are independent signs. The coefficients before splitting are $-1/2\pm3\epsilon_i/2$. Since squaring is $4$-Lipschitz on $[-2,2]$, the expected supremum on the right is at most
\[
 \E\sup_a \left(6\langle\epsilon,a\rangle-\tfrac12\nm a^2\right)\le18 W.
\]
For contraction, condition on all signs except one. Averaging the two suprema writes the result as a supremum over a pair $a,b$, with the varying term proportional to $a_i^2-b_i^2$. Bound by $4|a_i-b_i|$ and exchange $a,b$ if needed. All offsets remain unchanged in the sum. Repeat for each coordinate. The last inequality optimizes the radius on each direction. Combining these estimates proves the lemma.
\end{proof}

\subsection{A logarithm that cannot always be removed}

\begin{proposition}[One and two real dimensions]\label{pr:log}
At width one for a known iid symbol law with arbitrary training words allowed,
\[
 \mathcal R_M(n,H)\asymp_q\min\{1,(n/H)^2/M\},\qquad n>H\ge1 .
\]
For $d\ge2$ and two equiprobable symbols, even allowing arbitrary training lengths for the lower bound,
\[
 \mathcal R_M(n,H)\ge c\min\{1,\log(2+n)/M\}.
\]
At $n/2\le H<n$ and $H\ge2d-1$ the rate for this binary law is therefore $\Theta_d(\min\{1,\log(2+n)/M\})$.
\end{proposition}
\begin{proof}
At width one the response is $a\prod_i t_i^{N_i}$, where $|a|,|t_i|\le1$ and $N_i$ counts occurrences of letter $i$. For $\mu_i=\E N_i$ choose the largest odd $m_i$ at most $\max\{1,\min(H,\mu_i/2)\}$. Observe the empty word and the pure runs of lengths $1,m_i$ for each symbol with equal replication up to rounding. Fit the resulting mean vector by nearest feasible means. Its expected squared distance to the true vector is at most four times the sum of sample-mean variances, $O_q(1/M)$ for $M\ge2(1+2q)$. Use zero for smaller $M$ and whenever this improves the risk bound.

If the two mean vectors differ by at most $\delta$ per entry, then $|a-a'|\le\delta$ and $|a|\,|t_i^m-(t_i')^m|\le2\delta$ for each measured $m$. For $N_i\ge m_i$, recovering the $N_i$-th power from the odd $m_i$-th power is $N_i/m_i$-Lipschitz on $[-1,1]$, by differentiation on the two half intervals. For $N_i<m_i$ use the first power with factor $N_i$. Telescoping the product bounds the prediction difference by
\[
 \delta\left(1+2\sum_i(N_i/m_i+N_i\mathbf1_{\{N_i<m_i\}})\right).
\]
The second moment of $N_i/m_i$ is $O((n/H)^2)$ by the binomial variance and the choice of $m_i$. For $m_i>1$ the tail term has second moment at most $\mu_i^2 e^{-\mu_i/8}$ by a binomial tail bound. For $m_i=1$ it vanishes. Independence of the fresh word proves the upper bound. Theorem~\ref{th:stat} supplies the lower bound.

For width two encode the letters by planar rotations through $\theta$ and $-\theta$. On a fresh input let $S$ be the signed sum of its letters. Use the first coordinate at both ends with amplitude $\rho\le1$, giving $\rho\cos(\theta S)$. Take a grid of spacing $4/\sqrt n$ on $[\pi/8,\pi/4]$. Since $\E\cos(t S)=\cos(t)^n$, distinct grid functions have squared $L^2$ separation at least $\rho^2/2$ for large $n$. Each has squared norm at least $\rho^2/2$ and the two cross terms use the angle difference and sum, bounded after taking powers by $e^{-8}$ and $2^{-n/2}$. The grid has $K\asymp\sqrt n$ points. Every response, at any length, has magnitude at most $\rho$. The relative entropy to the zero model of the entire adaptive transcript is at most $M\rho^2/2$. This bounds mutual information for a uniform grid index by averaging. Take $\rho^2=\min\{1,(\log K)/(4M)\}$. Fano's inequality gives error probability bounded away from zero in identifying the index. Nearest-function decoding then bounds expected squared prediction error from below by $c\rho^2$. The test word is fresh, so after the transcript a prediction rule is a function on the whole test space. Randomization can be averaged out. Pad with zero coordinates for larger width, and use two constant responses at separation $M^{-1/2}$ for the bounded range of small $n$.
\end{proof}

The frequency packing uses the same obstruction as classical noisy line spectral estimation~\cite{tang}. Here the test distribution is a random sum of letters and each training word may be selected by the learner. The exponent $4d-2$ for the horizon ratio and the logarithmic cost at comparable horizons are separately sharp for fixed alphabet and width in the indicated regimes. Section~\ref{sec:joint} shows how they interact when the horizon ratio grows. Global least squares leaves open practical computation at growing width. A separate working note in the archive studies implementation at fixed parameter count and a two-stage linear program for the single-transition case.

\section{How much of the state must survive?}\label{sec:effective}

The multiplier for two five-dimensional models at length 64 exceeds $10^{13}$. Many states can disappear rapidly while a few continue to affect the answer. We first give a test of this explanation based entirely on states at short lengths, then derive a rule for models with a transient component. Each argument allows an arbitrary ambient Hilbert space. The sharp distance estimate below uses a terminal truncation of the same tree that proves Theorem~\ref{th:main}.

\subsection{Distance from a subspace using short probes}

Absorb any fixed initial segment into the start $x$. Split the remaining operations into $m$ successive blocks, and let $x_T=A_Tx$ for their ordered products. For $0\le s<m$ and $0\le j\le s$ set
\[
 B_j^{s}=\binom{m-j-1}{s-j},\quad W_j^s=\binom mj B_j^s,\quad
 C_s(p)^2=\sum_{j=0}^s (W_j^s)^2/p_j .
\]
These are the original constants with target $m$ and cutoff $s$.

\begin{theorem}[Escape from a subspace]\label{th:escape}
For any subspace $V$ of dimension at most $s$, any contraction $R$ into another Hilbert space and any list of contractions,
\begin{align}
 \nm{R x_{[m]}} &\le
 \sum_{\substack{|T|\le s\\m\in T}} B_{|T|}^s \nm{R x_T}
 +\sum_{\substack{|T|\le s\\m\notin T}} B_{|T|}^s
      \operatorname{dist}(x_T,V). \label{eq:escape}
\end{align}
For $R$ the orthogonal projection off $V$, all entries are distances. In this case the amplification from the short root mean square distance under the length law $p$ to the long distance has sharp constant $C_s(p)$.
\end{theorem}
\begin{proof}
If $s=0$, use contractivity. Otherwise normalize $x$ to a unit vector, omitting the trivial zero case. Stop the tree just before block $m$. The first truncation in Lemma~\ref{lem:tree} yields
\[
 x_{[m-1]}=G_{s-1}(m-1)+
 \sum_{S\subseteq[m-1],\,|S|=s}z_S(m-1).
\]
The identity and \eqref{eq:trunc} through any finite depth use only orthogonal projections onto finite path frames and their complements. The last-absent-position count applied to $G_{s-1}(m-1)$ gives a coefficient at most $\binom{m-|U|-2}{s-|U|-1}=B^s_{|U|+1}$ for each $x_U$ with $|U|\le s-1$. Applying $R A_m$ produces the first sum.

For every surviving depth-$s$ node, the $(s+1)$-dimensional path frame contains a unit direction $y_S$ perpendicular to $V$. Apply Lemma~\ref{lem:minor} to $\nm{q_S}y_S$, whose projection onto the frame is itself. Projecting the resulting subword expansion off $V$ gives
\[
 \nm{z_S(m-1)}\le\nm{q_S}
 \le\sum_{U\subseteq S}\operatorname{dist}(x_U,V).
\]
Each $U$ occurs at most $\binom{m-1-|U|}{s-|U|}$ times. As $R A_m$ is contractive this gives the second sum. For the distance claim use Cauchy--Schwarz as in Theorem~\ref{th:transfer}. For equality in the limit use $s+1$ coalescing diagonal modes and take $V$ to be the kernel of the normalized scalar readout. The ratio of distances is exactly the ratio of absolute responses in the interpolation construction.
\end{proof}

\smallhead{Two predictors.}
Let $P_i$ be orthogonal projections of ranks at most $s_i\ge1$. Set $b=s_1+s_2-1<m$, $P=P_1\oplus P_2$, $Q=I-P$, $L=[L_1,-L_2]$. For the joint state $x_T=x_T^1\oplus x_T^2$ put $e_T=\nm{Lx_T}$ and $q_T=\nm{Qx_T}$. Let $\mathcal E_p,\Delta_p$ be the respective short root mean squares under uniform choice within each size and any positive length law $p$ on $0,\ldots,b$. Then
\begin{equation}\label{eq:effpair}
 \mathcal E_m \le C_b(p)
 \big[\mathcal E_p+(\nm L_{\op}+\nm{LQ}_{\op})\,\Delta_p\big].
\end{equation}
Here one may average over full words and partitions. The multiplier on the original short discrepancy is unchanged.

To prove \eqref{eq:effpair}, test the long output against a unit dual vector and write $\ell$ for its composition with $L$. Put $a=\nm{\ell P}$ and $c=\nm{\ell Q}$. For $a>0$ take $V=\operatorname{ran}P\cap\ker\ell$, of dimension at most $b$. At each short word,
\[
 a\,\operatorname{dist}(x_T,V)
 =\sqrt{a^2 q_T^2+|\ell P x_T|^2}
 \le e_T+\sqrt{a^2+c^2}\,q_T .
\]
Apply Theorem~\ref{th:escape} for distances to control $|\ell Px_{[m]}|$. This term vanishes if $a=0$. Apply the distance result separately to each model with subspace $\operatorname{ran}P_i$ and cutoff $b\ge s_i$. The Euclidean triangle inequality combines the two bounds into $q_{[m]}\le\sum_{|T|\le b} B_{|T|}^b q_T$. The remaining readout costs at most $\nm{LQ}_{\op}q_{[m]}$. Take the supremum and use the same weighted Cauchy--Schwarz argument as before.

For a fixed rank, the best projection in each model is onto leading eigenvectors of the short second moment $\E_p[x_T^i(x_T^i)^*]$. Indeed $\Delta_p^2$ sums the discarded traces and the variational principle minimizes each. The data requirement matters. A forward shift on $e_0,\ldots,e_{b+1}$ with $A=(1-1/m)I+S/m$, $Se_j=e_{j+1}$ and $Se_{b+1}=0$ gives a simple test. Start at $e_0$, read $e_{b+1}$ and compare with zero. All short outputs vanish. Retaining $e_0,\ldots,e_{b-1}$ leaves residual $m^{-b}$ at length $b$ and zero earlier. The full output tends to $e^{-1}/(b+1)!$ as $m\to\infty$ for fixed $b$. Thus short output agreement does not by itself certify small hidden-state residuals, and the power $m^b$ can be necessary.

\subsection{Where to place the training lengths}\label{sec:warm}
In each model take unit-ball starts and readouts and let $P_i$ project onto a retained subspace of rank $s_i$. Write $Q_i=I-P_i$. For every letter assume
\[
 \nm{Q_i A P_i}_{\op}\le\delta_i,\qquad
 \nm{Q_i A Q_i}_{\op}\le\gamma_i<1.
\]
Keep a common prefix of $r$ tokens intact and use $m$ blocks in the remaining word. Denote by $\mathcal E_p^{(r)}$ the short error obtained by keeping this prefix and sampling a subset of the blocks by $p$. Set
\[
 h_i=\delta_i/(1-\gamma_i),\qquad
 D_i(j)=\min\{2,\,\gamma_i^r+h_i(1-\gamma_i^r)+\sqrt j\,h_i\}.
\]
\begin{corollary}[A retained prefix]\label{co:warm}
For $b=s_1+s_2-1<m$,
\begin{equation}
 \mathcal E_n\le C_b(p)\mathcal E_p^{(r)}
 +\sum_{i=1}^2\left[D_i(m)+\sum_{j=0}^b W_j^b D_i(j)\right].
 \label{eq:warm}
\end{equation}
If both retained spaces are invariant and $\gamma_i\le\gamma$, the additive term is at most $2(1+K_{m,b})\gamma^r$.
\end{corollary}
\begin{proof}
After each token the omitted norm obeys $z'\le\gamma_i z+\delta_i$. Summing the recursion gives the first two terms in $D_i$ as the cost of dropping the prefix's omitted component. Starting from the resulting projected state, the omitted norm of the actual continuation is at most $h_i$ at every boundary. Compare that continuation $x$ with the one resetting by projection after each block, $y$. For the next block $B$,
\[
 \nm{Bx-P_i By}^2=\nm{Q_i Bx}^2+\nm{P_i B(x-y)}^2\le h_i^2+\nm{x-y}^2.
\]
This gives the square-root term. Both states have norm at most one. Apply Theorem~\ref{th:main} to the two reset dynamics jointly. Charge the comparison cost once at the full word and once per short subword with its individual coefficient. Take root mean squares.
\end{proof}

For single-token blocks under invariance, look for the first integer $0\le r\le H-b$ satisfying $2(1+K_{n-r,b})\gamma^r\le\eps$. An explicit sufficient value for $0<\gamma<1$ is $\lceil\log(2(1+K_{n,b})/\eps)/\log(1/\gamma)\rceil$ if it fits. The training lengths are then $r,\ldots,r+b$ with masses \eqref{eq:design} calculated for $n-r$. If both summands reduce every letter, the additive allowance improves to $2\gamma^{r+m}+2\sum_j W_j^b\gamma^{r+j}$ by dropping the decoupled omitted response directly. Longer blocks of size at most $\lfloor(H-r)/b\rfloor$ reduce $m$ while keeping the largest probe within budget. If no feasible prefix exists the claimed accuracy does not follow.

\smallhead{Why a prefix can fail.}
Take a neutral prefix of any length with transition $\mathrm{diag}(1,0)$ and then repeat
\[
 A=\begin{pmatrix}1-\delta^2&\delta\\\delta&0\end{pmatrix},\qquad 0<\delta<1.
\]
The eigenvalues are $1,-\delta^2$. Start and read on the first coordinate, and compare with its one-dimensional compression. All probes through one retained token agree and the omitted diagonal is zero. The full discrepancy is
\[
 \frac{1+\delta^2(-\delta^2)^m}{1+\delta^2}-(1-\delta^2)^m
 \longrightarrow 1-e^{-1}
 \quad\text{when }\delta\to0,\ m\delta^2\to1 .
\]
An arbitrarily long prefix cannot remove the leakage that later tokens keep creating.

\section{When horizon and frequency costs multiply}\label{sec:joint}

Put $K=n/H$, $L_n=\log(2+n)$ and $[x]_1=\min(1,x)$. In the experiment of Theorem~\ref{th:stat}, take fixed $d,q$, a known iid test law $\nu$ and $n>H\ge 2d-1$. A pilot can remove a power of $K$ from the logarithmic upper term. A separate construction shows why it is difficult to remove all such powers. Even with only rotations as transitions, a slow state can hide a frequency both on the way into an oscillating plane and on the way back out.

\subsection{A pilot bound for arbitrary switched contractions}
\begin{proposition}\label{pr:pilot}
For $d\ge2$, with constants depending only on $d,q$,
\[
 \mathcal R_M(n,H)\le C_{d,q}
 \left[\frac{K^{4d-2}+K^{4d-3}\log(2+H)}{M}\right]_1 .
\]
In particular the power term in Theorem~\ref{th:stat} gives the exact order when $K\ge\log(2+H)$.
\end{proposition}

\smallhead{A mean-square version of the tree.}
Let $B_1,\ldots,B_k$ be independent identically distributed $D$-dimensional matrices with $\E B_i^*B_i\preceq I$. The pair of endpoints $u,v$ may be random but must be independent of all of the matrices. Then
\begin{equation}\label{eq:MS}
 \nm{u^* B_{[k]}v}_{L^2}\le C_D(1+k)^{D-1}
     \max_{0\le j<D}\nm{u^* B_{[j]}v}_{L^2}.
\end{equation}
To check this assume $k\ge D$ and condition on the endpoints. The algebra of Section~2 is unchanged. We claim the coefficient of $B_Tv$ has conditional second moment at most $\binom{k-|T|-1}{D-1-|T|}^2$ given the operators at $T$. Normalize $v$ as before. For one determinant contribution fix its terminal run of $h$ positions, its omitted index $t=k-h$, its preceding list $S=(i_1,\ldots,i_a)$ and its retained indices $J\subseteq[a]$. Condition first on all the operators at $S$ and after $t$. The path frame is fixed. Between births the squared norm of the continuing vector divided by $\nm{q_S}^2$ for the current node is nonincreasing in conditional expectation. This follows from independence, the mean-square assumption and orthogonal projection. At a birth, \eqref{eq:rule} cannot increase the normalized norm even pointwise. Consequently the final column of the determinant in \eqref{eq:minor} has conditional expected squared norm at most one, using the fresh $B_t$.

By Hadamard, the conditional second moment of that contribution is at most $\prod_{j\notin J}\nm{B_{i_j}u_{j-1}}^2$, where the $u_{j-1}$ are path-frame unit vectors. For an absent branch use zero contribution and arbitrary unit-vector extensions depending only on preceding positions. Integrate the omitted $i_j$ in reverse order. Their frame vectors are determined before the corresponding step, so each factor costs at most one even conditional on the retained operators. Conditional Minkowski and the same count as in Theorem~\ref{th:main} give the claim. Condition on $T$'s operators before integrating each short scalar, then sum the coefficient bounds to obtain \eqref{eq:MS}. The case $k<D$ is immediate.

\begin{proof}[Proof of Proposition~\ref{pr:pilot}]
Let $s=\max(1,\lfloor H/(2d)\rfloor)$, $k=\lfloor n/s\rfloor$ and $r=n-ks$. The target is an initial $r$-letter prefix and $k=O_d(K)$ independent blocks of $s$ letters. Use short lengths $r+js\le H$ for $0\le j\le b=2d-1$. Write $T_j$ for the response as a function of the prefix and $j$ blocks. All function norms below use their independent iid word laws.

On half the observations fit a proper least-squares pilot with $j$ uniform on $0,\ldots,b$. Lemma~\ref{le:poly} bounds $\E\max_{j\le b}\nm{T_j-\widetilde T_j}_2^2$ by $C_{d,q}\log(2+H)/M$. Conditional on this pilot let $P$ be the orthogonal projection onto the span of its $d^2$ transition-entry functions on a block, and $P_0$ the analogous projection onto the prefix state coordinates. Write $\Pi_j=P_0\otimes P^{\otimes j}$. The pilot belongs to these spaces, so
\[
 \Delta^2:=\max_{j\le b}\nm{(I-\Pi_j)T_j}_2^2
 \le\max_{j\le b}\nm{T_j-\widetilde T_j}_2^2.
\]
A projected response is computed by projecting each entry of each block matrix and prefix state separately, by independence. The resulting matrices satisfy the hypothesis of \eqref{eq:MS}, since $\E\nm{(PA)x}^2\le\E\nm{Ax}^2\le\nm{x}^2$ for fixed $x$. Pointwise contraction after projection is unnecessary.

Allocate the second half equally across $j\le b$ up to rounding. Estimate $\Pi_j T_j$ in an orthonormal product basis by averaging each basis function times the noisy label. Conditional on the pilot, there are at most $d(d^2)^j$ coefficients, each measured with second moment at most two. The summed expected squared error is $O_d(1/M)$. Fit a feasible recurrence to the projected coefficients by minimizing the sum of squared discrepancies within $1/M$. Truth is feasible, so its projected short differences from the fit satisfy the same order by the triangle inequality. A countable dense search suffices for measurability. Bounded sample sizes are covered by zero prediction. Predict $\Pi_k\widehat T_k$. Equation~\eqref{eq:MS} in dimension $2d$ on the projected direct sum gives expected projected squared error $O_d(K^{4d-2}/M)$.

For the orthogonal remainder let $Q_i$ apply the complementary projection at coordinate $i$ only, including prefix coordinate zero. These projections commute, so
\[
 \nm{(I-\Pi_k)T_k}_2^2\le\sum_{i=0}^k\nm{Q_iT_k}_2^2 .
\]
For $i=0$, \eqref{eq:MS} in dimension $d$ bounds the term by $C_d(1+k)^{2d-2}\Delta^2$. At $i>0$, the marked matrix is $(I-P)A$. Use \eqref{eq:MS} on the $k-i$ subsequent blocks, absorbing the earlier part into the initial state. Then use it on the $i-1$ preceding blocks, absorbing the marked matrix and shortened suffix into the readout. The independence condition holds both times. The remaining short product contains one marked site and at most $2d-1$ blocks, so its norm is at most $\Delta$. Thus each term costs at most $C_d(1+k)^{4d-4}\Delta^2$. Sum over sites, average over the pilot, and add the projected squared error. Zero prediction supplies the cap.
\end{proof}

\subsection{A commuting comparison}

For any fixed nondegenerate symbol law, put $a=\lfloor d/2\rfloor-1$. If $N(x)$ counts symbols in a set of mass $s\in(0,1)$, consider
\[
 f_\theta(x)=\rho\,2^{-a}(1-e^{-|x|/n})^a\cos(\theta N(x)).
\]
These use $a+1$ planes. On plane $j$ multiply every operation by $e^{-j/n}$ and rotate by $\theta$ exactly on the selected letters. Distribute the signed binomial coefficients between the endpoints using square roots of $2^{-a}\binom aj$, putting the sign and $\rho\le1$ on the readout. All transitions commute. Every short response has magnitude at most $\rho K^{-a}$. At test length
\[
 |\E e^{it N}|\le e^{-2ns(1-s)\sin^2(t/2)} .
\]
The proof of Proposition~\ref{pr:log} now applies on $[\pi/8,\pi/4]$ with spacing $C_s/\sqrt n$ for a sufficiently large $C_s$. It gives a lower bound $c_{d,s}[K^{2a}L_n/M]_1$. This exhibits multiplication from width four. The next construction strengthens the power even for a fair binary source.

\subsection{Entry to and exit from a hidden rotation}

Set $\beta=\min\{1,n(1-\max_x\nu_x)\}$, allowing the law to vary. The next result concerns matrices in the special orthogonal group $SO(d)$, a subclass of the original model.

\begin{theorem}[Two passages through a slow state]\label{th:rot}
For $d\ge3$ put $p=d-3$. With $b=2d-1$ for even $d$ and $b=2d-2$ for odd $d$,
\begin{equation}\label{eq:rot}
 \mathcal R_M^{SO(d)}\ge c_d\left(
 [K^{2b}/M]_1+\beta[K^{2p} L_n/M]_1+\beta^2[K^{4p} L_n/M]_1\right).
\end{equation}
For unrestricted contractions one may take $b=2d-1$ at every width.
\end{theorem}
\begin{proof}
\emph{The power term.} For even $d$, $\sin^{2d-1} t$ is a linear combination of $d$ sines with odd frequencies through $2d-1$. The absolute coefficients sum to one by the binomial theorem. Assign half the harmonics to each of two models, negating the coefficients in the second model. Realize $a\sin(mh/n)$ by a planar rotation through $m/n$ repeated $h$ times, starting and ending on different axes with amplitudes $\sqrt{|a|}$ and $\operatorname{sgn}(a)\sqrt{|a|}$. For odd $d$ use $\sin^{2d-2}t$ with its constant and $d-1$ cosine terms. Split the cosine terms equally and put the constant on a spare fixed axis in one model. Both models obey the endpoint constraints. Scale both readouts by $\rho=\min(1,K^b/\sqrt M)$. The difference at length $h$ is $\rho\sin^b(h/n)$, bounded by $\rho K^{-b}$ in training and equal to $\rho\sin^b(1)$ at test. The two-point argument of Theorem~\ref{th:stat} applies. That theorem supplies the unrestricted power. The power term absorbs bounded $n$ in the rest of the proof.

\emph{The two word-dependent models.} Assume $\beta>0$. Group the symbols into two classes with smaller mass $\tau\in(0,1/2]$ such that $\min(1,n\tau)=\beta$. When one symbol has at least half the mass, take the others as the smaller class. Otherwise accumulate mass to first reach $1/4$ and take the smaller side, whose mass is at least $1/4$. Write
\[
 X=\frac{\mathbf 1_{\rm small}-\tau}{\sqrt{\tau(1-\tau)}},
 \qquad \delta=\tfrac18\sqrt{\beta/n}.
\]
Then $\E X=0$, $\E X^2=1$ and $|\delta X|\le1/8$ even at vanishing mass. Use path coordinates $e_0,\ldots,e_p$ and a separate plane with first axis $e$. Write $v=e_0$, $w=e_p$, let $J$ shift forward on the path and kill $w$, and put
\[
 G=(J-J^\top)/2,\qquad D=\exp(G/n),\qquad
 A_X(\theta)=C_X(D\oplus R_\theta).
\]
Here $R_\theta$ rotates the separate plane through $\theta\in[\pi/8,\pi/4]$. The kick $C_X$ is a rotation in the ordered plane $(w,e)$ with sine $\delta X$ and positive cosine. It fixes every other axis. Start at $v$. For $r=1$ use readout $\rho e$ and for $r=2$ use $\rho v$. These are two separate families, with $0<\rho\le1$.

\emph{Any short word.} For a fixed word of length $h$, replace $D$ by $\exp(zG)$, keeping the kicks fixed, and call the response $F_\theta(z)$. The $k$th derivative of a transition has norm at most one on the real line since $\nm G_{\op}\le1$. The multinomial rule gives $|F_\theta^{(k)}|\le\rho h^k$. Insert coordinate resolutions before and after the kicks and exponentials. At zero each path derivative of order $l$ is $G^l$ and traverses at most $l$ path edges. To depend on $\theta$, a nonzero coordinate path must reach the rotating plane, using at least $p$ path edges, and for the second readout must also return. Thus $F_\theta-F_{\theta'}$ has zero derivatives of all orders below $rp$ at zero. Taylor's theorem at $z=1/n$ gives
\begin{equation}
 |f_\theta(x)-f_{\theta'}(x)|\le 2\rho(h/n)^{rp}/(rp)!\le 2\rho K^{-rp}
 \quad (h\le H). \label{eq:rot-short}
\end{equation}
For $p=0$ use the norm bound. This estimate is uniform over all choices of kicks, including sequences deliberately aligned to a candidate frequency.

\emph{The long iid response.} Put $\kappa=\E\sqrt{1-\delta^2 X^2}$, so $1-\kappa\le\delta^2\le1/(64n)$. Then $\E A_X=U\oplus V_\theta$ where
\[
 U=(I-(1-\kappa)ww^\top)D,\qquad V_\theta=(I-(1-\kappa)ee^\top)R_\theta.
\]
The off-diagonal blocks of $\E[XA_X]$ are $\delta ew^\top D$ and $-\delta we^\top R_\theta$. Its path-to-path block is independent of $\theta$ but need not vanish. Write
\[
 a_i=w^\top D U^{i-1}v,\quad b_j=v^\top U^{n-j}w,\quad
 c_y(\theta)=e^\top R_\theta V_\theta^{y-1}e,\quad y\ge1 .
\]
By independence, multiplying by a centered variable inserts $\E[XA_X]$ at that position and leaves $\E A_X$ elsewhere. Thus for $1\le i<j\le n$,
\begin{align}
 r=1:\quad \E[X_i f_\theta]&=\rho\delta a_i\kappa c_{n-i}(\theta),\nonumber\\
 r=2:\quad \E[X_iX_j(f_\theta-f_{\theta'})]
 &=-\rho\delta^2 a_i b_j\big(c_{j-i}(\theta)-c_{j-i}(\theta')\big).
 \label{eq:degree}
\end{align}
The first line uses $e^\top V_\theta^{n-i}e=\kappa c_{n-i}(\theta)$. In the second line any term staying on the path cancels in the difference, while exactly one crossing cannot reach the readout.

For $y\le n$, telescoping yields $|c_y(\theta)-\cos(y\theta)|\le(y-1)(1-\kappa)\le1/64$. Also $|a_i|,|b_j|\ge c'_d>0$ whenever $i,n-j\ge n/5$. Indeed use $t$ copies of $D$, $n/5\le t\le n$, attenuating $w$ by $\kappa$ after some or all of them. Expand the exponentials. The unique monotone walk of length $p$ connecting the endpoints in either direction contributes in magnitude at least $\kappa^t(t/2n)^p/p!$, since the sum of reciprocal factorial weights for distributing $m$ edges over $t$ factors is $t^m/m!$. All such terms have common sign. There are at most $\binom{p+2l}{l}$ walks of length $p+2l$. Relative to $(t/2n)^p/p!$, higher orders cost at most
\[
 \sum_{l\ge1}\frac{(t/2n)^{2l}p!}{l!(p+l)!}\le e^{1/4}-1<63/64\le\kappa^t .
\]

Take $I=[\lceil n/5\rceil,\lfloor n/4\rfloor]\cap\mathbb Z$ and a grid of $N\asymp n$ frequencies in $[\pi/8,\pi/4]$ at spacing $4096/n$. For sufficiently large $n$, $|I|\ge n/25$. The average of $e^{iyt}$ over $y\in I$ has modulus at most $1/(|I||\sin(t/2)|)$, below $1/16$ at distinct grid differences, sums and doubled frequencies. The cosines therefore have pairwise root mean square distance at least $1/\sqrt2$, and the $c_y$ have distance at least $1/2$. For the first line of \eqref{eq:degree} use $i=n-y$, $y\in I$. For the second use $i,y\in I$ independently and $j=i+y$. The functions $X_i$ are orthonormal, as are the functions $X_i X_j$ for $i<j$. Bessel's inequality gives
\[
 \nm{f_\theta-f_{\theta'}}_{L^2(\nu^n)}^2
 \ge c_d\rho^2 n^r\delta^{2r}=c'_d\rho^2\beta^r .
\]
This step extracts the frequency without restricting the number of minority symbols.

\emph{Testing.} For either family the transcript relative entropy between any pair is at most $2M\rho^2 K^{-2rp}$ by \eqref{eq:rot-short} and the Gaussian chain rule. Set $\rho^2=[K^{2rp}\log N/(16M)]_1$. The mutual information for a uniform frequency index is at most $(\log N)/8$. Apply Fano and nearest-function decoding as in Proposition~\ref{pr:log}. The maximum of the three resulting lower bounds implies \eqref{eq:rot} up to a constant.
\end{proof}

\smallhead{Sharper upper bound in the supplement.}
Under the same terminal Gaussian experiment with known iid letters, the argument in \emph{Improved-upper} of the supplementary material sharpens the second term of Proposition~\ref{pr:pilot}. For fixed $d\ge 2$ and alphabet size $q$ the upper bound becomes
\[
 C_{d,q}\min\left\{1,\frac{K^{4d-2}+K^{4d-5}\log(2+H)}{M}\right\}.
\]
It averages over lengths to exclude a rotation alias and uses a centered covariance recursion to control repeated exits. Thus $K^3\gtrsim\log(2+H)$ suffices for the power term to dominate. The stronger lower bounds in \emph{Fixed-design} restrict how words may be chosen and cannot be substituted for the adaptive lower bound.

\smallhead{What remains open.}
At each fixed nondegenerate iid law and $d\ge4$, the logarithmic term now costs at least $K^{4d-12}L_n$ in the uncapped risk numerator. A purely additive bound $K^{4d-2}+L_n$ fails. Indeed choose $K\asymp L_n^{1/(4d-2)}$ with $M$ above both numerators. Already at $d=4$ the commuting construction costs $K^2 L_n$ while the switched construction costs $K^4 L_n$. These are lower bounds from particular families. For $d=2,3$ the lower bounds here give only the additive obstruction. Proposition~\ref{pr:pilot} still leaves a gap for intermediate ratios at all these widths. The deterministic sharp transfer law alone does not settle statistical estimation.

\section{Finite checks and fitted recurrences}\label{sec:tests}
\subsection{Testing the identity}
We implemented the coefficient formula by enumerating the final run and the preceding list, forming each projected continuation and taking the indicated principal minors. This bypasses explicit construction of $G_a$. We compared the reconstruction with direct matrix multiplication, including cases with zero residual and nearly dependent frames. For numerical stability, the implementation propagates $z_S/\nm{q_S}$ and discards residuals below $10^{-12}$. This tolerance is absent from the proof.

Across 630 products with $D=1,\ldots,6$, lengths $D,D+2,10$, and seven ensembles, the maximum vector residual was $9.03\cdot10^{-13}$ or smaller. The largest coefficient-to-cap ratio was $1+8.9\cdot10^{-16}$ to the reported precision. The ensembles include dense real and complex contractions, real orthogonal and complex unitary matrices, rank-deficient and scalar examples, and near-identity products. These tests include noncommuting orderings.

A second calculation used exact rational remainders for $D=1,\ldots,9$, $n\in\{D,2D,4D,64\}$ and nodes $1-i\delta$ for $1\le i\le D$. At all 144 combinations of dimension, length and positive spacing, the coefficients had the prescribed signs and met their caps. With spacing $10^{-6}$ the smallest ratio of total absolute coefficient mass to $K_{n,b}$ was $0.9997002$ to seven places. Remainders at the repeated node one agreed exactly with the integer formula.

\subsection{A test using noisy measurements}
A worst-case error multiplier need not predict the best training distribution on a given task. We tested this before making any claim about estimator performance. We specified a two-mode task, three spectra, three target lengths, five noise scales and the fallback rule before running the fit. Only the algebra checks preceded this design.

The truth is $f(j)=.37r^j+.47s^j$. The learner knows the number of modes but none of the four parameters. It observes
\[
 Y_j=f(j)+\frac{\sigma}{\sqrt{p_j}}Z_j,\qquad 0\le j\le3,
\]
with independent standard normal $Z_j$. This models the large-budget limit of allocating independent sample averages, holding total precision fixed. The scale $\sigma$ is the noise of a full-budget mean. It is not the per-example noise in Theorem~\ref{th:stat}.

We used ordinary Prony interpolation~\cite{prony}. Solve $Y_{j+2}=aY_j+cY_{j+1}$ at $j=0,1$, find the two roots of $x^2-cx-a$ and fit amplitudes to the first two measurements. If the solution is singular, roots are nonreal or outside $[0,1]$, or amplitudes are negative or sum to more than one, return the most recent observation $Y_3$ clipped to $[0,1]$. This fallback is deliberately simple and affects the higher-noise results. We reused the same 10,000 independent vectors of standard normals across designs. The 135 cells are paired, not independent samples of performance across different tasks.

\begin{table}[tbp]
\centering\small
\caption{Unconditional root mean squared prediction error at length 16. The right column counts fallback uses in 10,000 fits under the transfer design. All spectra, targets, noise levels and fit diagnostics are in the archive.}
\label{tab:fit}
\medskip
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$(r,s)$ & $\sigma$ & Equal lengths & Equal subsets & Transfer & Fallbacks\\
\midrule
$(.93,.99)$ & $10^{-8}$ & $2.52\,10^{-5}$ & $8.44\,10^{-5}$ & $2.25\,10^{-5}$ &0\\
$(.50,.96)$ & $10^{-8}$ & $1.45\,10^{-6}$ & $3.17\,10^{-6}$ & $1.35\,10^{-6}$ &0\\
$(.20,.55)$ & $10^{-8}$ & $3.65\,10^{-10}$ & $3.96\,10^{-10}$ & $4.10\,10^{-10}$ &0\\
\midrule
$(.93,.99)$ & $10^{-4}$ & .1783 & .1926 & .1763 &5,410\\
$(.50,.96)$ & $10^{-4}$ & .01477 & .03551 & .01370 &0\\
$(.20,.55)$ & $10^{-4}$ & $3.76\,10^{-6}$ & $4.19\,10^{-6}$ & $4.25\,10^{-6}$ &0\\
\bottomrule
\end{tabular}
\end{table}

For $(.93,.99)$ at length 16 and $\sigma=10^{-8}$ the transfer design reduced error by about $11\%$ against equal lengths and $73\%$ against equal subsets. For $(.20,.55)$ it increased error relative to both controls. The target itself is small in the latter case. At higher noise the slow example frequently returned the fallback. Table~\ref{tab:fit} includes these outcomes.

A local calculation explains the trend. Let $h_j$ be the coefficients of the remainder of $x^n$ modulo $(x-r)^2(x-s)^2$. The proof of Theorem~\ref{th:info} gives the gradient of the forecast in the four measured values. The local standard deviation is therefore $\sigma\sqrt{\sum h_j^2/p_j}$. Its spectrum-specific optimum is $\sigma\sum|h_j|$, at masses proportional to $|h_j|$. For $(.93,.99)$ and length 16, the transfer design predicts $2.2680\cdot10^{-5}$ against the best local value $2.2665\cdot10^{-5}$ at scale $10^{-8}$. For $(.20,.55)$ the two are $4.1222\cdot10^{-10}$ and $2.9039\cdot10^{-10}$. The spectrum-specific optimizer knows the true nodes and is only a diagnostic. Classical polynomial extrapolation design already uses interpolation weights~\cite{hoel}. Our minimax masses follow from a bound valid across ordered, input-dependent products.

\subsection{How much depends on the scalar solver?}

A second fit uses the same first 128 noise vectors per cell at three pole pairs, two targets and three noise levels, for 6,912 paired datasets. We minimize the $p$-weighted residual sum of squares plus $.01\sigma^2$ times the squared norm of the four parameters. The projected damped Gauss--Newton iteration constrains poles to $[0,1]$ and amplitudes to be nonnegative with sum at most one. It uses 15 starting points and 92 steps, with no guarantee of a global optimum. At the close poles $(.93,.99)$ with $\sigma=10^{-4}$, transfer to length 16 yielded RMSE $.17115$ with Prony and $.02863$ with the constrained fit. In the same paired sample the constrained fit gave $.02862$ for equal lengths and $.03398$ for equal subsets. The dominant improvement in this example came from changing the estimator. The fallback rate in this smaller paired sample was $50.8\%$ under transfer, distinct from the full-sample count in Table~\ref{tab:fit}.

\subsection{Noncommuting inputs and the timing of observations}\label{sec:fitinput}

We trained a planar recurrent learner on binary words for 16 paired teachers. On letter $a$ it applies $R_{\theta_a}\mathrm{diag}(e^{-u_a},e^{-v_a})$. The two angles, four decay rates and two readout coordinates were fitted by bounded L-BFGS from three common starts, choosing the smallest training objective. Teachers have a slow plane with rotations of opposite sign and letter-specific attenuations. Their commutator Frobenius norms range from $.00042$ to $.00208$, so the noncommutation is weak. The width-two teacher starts on the first axis and has readout norm $.68$. The width-64 teacher adds 31 transient planes, each rotating on zero and reflecting on one with norm factor $.85$. These planes share total output weight $.32$. Splitting the weights between input and readout by square roots gives unit-ball endpoints. The learner always fits a single plane, deliberately omitting the transient coordinates in the second experiment.

We used training ceilings $H=3,8,16$, with independent Gaussian label noise of standard deviation $.01$. The primary budget is 2,048 labels. A second budget fixes input tokens at 3,072, 8,192 and 16,400 respectively, with no per-label charge. The last number is a common multiple of 16 and the five-token spacing of a block comparator. We corrected an infeasible initial budget of 16,384 and reran every arm at that ceiling. Designs use the target $n=64$ and are reused at 128. Transfer allocates observations over lengths zero through three by \eqref{eq:design}. Its shifted version keeps the first $H-3$ tokens and applies the law at remaining target $64-(H-3)$. The equal-subset comparator uses masses proportional to $\binom{64}j$ on $0,\ldots,H$. Every positive-mass length receives at least one measurement. The supplement records the exact counts, starts, noise and all fitted parameters.

Each teacher uses 4,096 common fresh test words. The estimand is the mean of the 16 individual test RMSEs. Each paired standard error (SE) is the sample standard deviation of the 16 differences divided by four. These are descriptive comparisons within this generator. Nine of the 1,152 selected fits failed the solver's convergence test, all in fixed-length arms. We kept all of them.

\begin{figure}[tbp]
\centering
\includegraphics[width=.99\linewidth]{paired.pdf}
\caption{Prediction at length 64 with 2,048 labels. Light lines connect the same teacher across schedules. Dark diamonds mark mean test RMSE, with lower values better. The two panels use different vertical scales. Changing the observation window has a larger effect here than redistributing weight within the late window.}
\label{fig:paired}
\end{figure}

\smallhead{The two-state experiment.}
At $H=3$ and $n=64$, transfer gave $.05462$ against $.10729$ for equal subsets, a paired saving of $.05267$ (SE $.01574$). The ratio was $1.96$, below the hypothesized range of $5$ to $25$. Against equal lengths the saving was $.00248$ (SE $.00668$), with wins on eight of 16 teachers. At target 128, equal lengths scored $.07418$ and transfer $.07535$. Training solely at length three gave $.32121$ at target 64. In the unrestricted model, negating every transition and multiplying the readout by $(-1)^H$ preserves all training values at $H$ and reverses the sign at opposite parity. The fitted angles are bounded to $[-.55,.55]$, so this symmetry alone does not explain the poor fixed-length results.

\smallhead{The 64-state experiment.}
At $H=16$ and target 64, moving the weighted window from $0$--$3$ to $13$--$16$ reduced $.32273$ to $.10131$, a paired saving of $.22142$ (SE $.00675$), winning on all 16 teachers. The corresponding matched-token comparison was $.32287$ versus $.09918$ (SE of saving $.00820$). But equal weights on $13$--$16$ scored $.10024$ at matched labels, lower by $.00107$ (SE $.00085$). At target 128, the early, late and equal-late schedules scored $.21745$, $.13979$ and $.13883$ respectively. Figure~\ref{fig:paired} illustrates why timing and weighting require separate controls.

There is no useful worst-case guarantee at these experimental parameters. With $\gamma=.85$, $b=3$, $H=16$ and $n=64$, the smallest value of $2(1+K_{m,b})\gamma^r$ over integer $r=0,\ldots,13$ with largest feasible blocks is $3{,}393.04$. The trivial discrepancy cap is two. The experiment measures a specific misspecified fit on synthetic data. It does not establish the performance of large trained sequence models.

\subsection{Checks of the new bounds}

We tested \eqref{eq:escape} and its distance specialization on 300 cases each, including complex unitary and singular transitions. The largest observed ratios of left to right sides were $.99831$ and $.50985$, respectively. A separate 35-case rational coalescence check attained at least $.99999997$ of the distance constant in every case. For \eqref{eq:degree} we enumerated all 4,096 binary words of length 12 in each of 16 width and mass settings. The largest absolute errors in the degree-one and degree-two formulas were below $1.6\cdot10^{-16}$. At $n=200{,}003$ we checked 570 frequency pairs over three symbol laws, with smallest empirical root mean square distance between the two $c_y$ vectors above $.998$. These calculations check the identities, without testing a global minimax estimator.

\section{Relation to earlier work and limits}

\smallhead{Exact equivalence and low support.}
The short distinguishing-word principle for weighted automata follows from dimension growth~\cite{kiefer}. For a specified list of matrices, successive spans of all subword states are nested. Every strict increase adds at least one dimension, and retaining a basis at each increase yields an exact spanning statement at length $D-1$. Low-support concentration for algebraic branching programs with invertible constant parts~\cite{agks} is a related coefficient-span argument. Neither a span alone nor an exact equivalence test bounds the cost of extrapolating errors with an ill-conditioned basis. The local orthogonalization in our proof resembles Arnoldi iteration. The simultaneous coefficient bounds depend on the two-level recursion and on grouping terms by the last missing index.

\smallhead{Prediction and learning.}
Numerical reduction of probabilistic automata~\cite{wachter}, distributional generalization bounds for weighted automata~\cite{balle}, spectral learning of recurrent models~\cite{rabu} and work on length and compositional generalization~\cite{ahuja} address neighboring problems. We do not assume a chosen Hankel submatrix has a positive singular-value margin. We also make no claim about the implicit bias of a particular optimizer. Tyagi~\cite{tyagi} studies what a repeated contractive transition can hide about a persistent impulse response when there is one unit eigenvalue and a stable spectral cap. The operation in the present theorem can change with every input. The target is a finite ordered word and our sharp quantity is relative amplification.

\smallhead{Which assumptions carry the conclusion?}
The geometry matters. The local compressions use a common Hilbert norm. A spectral-radius bound on each factor alone permits unbounded transient growth. For example, two oppositely directed, arbitrarily scaled off-diagonal matrix units have zero spectral radius individually but their product can amplify without limit. Starting and reading at the first basis vector gives zero singleton values and unbounded pair value at $D=2$. Similarly, a recurrence with hidden nonlinear gating may count toward a threshold and exhibit no short response. Our theorem covers gates determined by the retained symbol, with the same operation on that symbol across all queried subwords.

The error law depends on the observation interface. A fixed-length training set with no blanks need not reveal the shorter outputs used here. Two scalar models with transitions $1,-1$ and identical endpoints agree at every even length yet disagree at all odd lengths. If a guaranteed identity symbol is available, padding lets one implement each required length within a fixed budget. Supplying the identity is a real assumption.

\smallhead{Effective dimension and length generalization.}
Singular-value automata~\cite{svdauto} use a canonical representation tied to infinite Hankel matrices. Balanced truncation of switched linear systems~\cite{balanced} bounds input--output errors using reachability and observability Gramians under stability hypotheses. Here \eqref{eq:escape} concerns distance from any chosen subspace on an individual finite list, including unitary dynamics. Its statistical form requires either state information or additional assumptions such as the invariant decomposition of Corollary~\ref{co:warm}. Whether a learner with passive short labels can identify useful projections under weaker conditions remains open. Buitrago Ruiz and Gu~\cite{unexplored} experimentally improve length generalization by changing the initial states seen in training. Our study varies the lengths at which labels are taken. Both interventions can change the distribution of visited states.

\smallhead{Frequency estimation.}
The exterior evaluation of a sparse Fourier sum is closely related to deterministic extrapolation bounds~\cite{fourier}. In Theorem~\ref{th:rot} a long response is a function of a random word. Its degree-two coefficients expose an oscillator even when the response to every permissible training word changes only at high order. The loss, observation law and uniformity over adaptive measurements distinguish this argument from estimating a sinusoid on a fixed time grid.

\smallhead{Reproduction.}
The companion archive includes the mathematical development, independent proof checks, search records, numerical protocols, Python source, and all tables. Tests ran on CPU using Python 3.12, NumPy 2.3.5, SciPy 1.17.0 and a C++ kernel for planar training. The programs generate their inputs locally. All figure and table values are determined by the formulas or archived measurements. No pretrained network, model API or accelerator was used.

\end{document}